\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Higher-Dimensional Hanan Grids and Exact Small-Terminal Rectilinear Steiner Ratios}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study $d$-dimensional rectilinear ($L_1$) Steiner minimum trees for fixed small terminal counts $2 \le n \le 2d$, contextualizing our results within the known literature of Hanan (1966), Graham and Hwang (1976), Snyder (1992), Andreae and Bandelt (1995), and Cieslik (2001). First, exploiting exact coordinate-axis separability of the $L_1$ metric, we give a self-contained $1$-dimensional affine-sliding coordinate-snap proof of the $d$-dimensional Hanan Grid placement theorem over $\mathbb{Z}^d$ for all $d \ge 1$. Second, combining the universal $n$-terminal metric lower bound $\mathrm{SMT}(P)/\mathrm{MST}(P) \ge n/(2n - 2)$ (a special case of Andreae and Bandelt, 1995; Cieslik, 2001, Theorem~9.9.1) with the signed-coordinate cross-polytope construction (appearing at $n = 2d$ in Cieslik, 2001, Section~4.3), we determine the exact fixed-terminal rectilinear Steiner ratio $\rho_{d,n}(L_1) = n/(2n - 2)$ for every $d \ge 1$ and every $2 \le n \le 2d$; in particular, in $d = 3$ we obtain $\rho_{3,3} = 3/4$, $\rho_{3,4} = 2/3$, $\rho_{3,5} = 5/8$, and $\rho_{3,6} = 3/5$. The Graham--Hwang conjecture $\rho_d(L_1) = d/(2d - 1)$ for $n > 2d$ terminals remains open for all $d \ge 3$. Third, we report exact 3D Hanan-grid Dreyfus--Wagner computations for $n = 7, 8$ and structured multi-star searches up to $n = 40$, finding no configuration below $3/5$. The underlying discrete coordinate-placement theorem, integer Euler-tour averaging inequality, and signed-basis $L_1$-distance identities (rather than full continuous-plane optimization statements) are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, commit \texttt{0e1d600}).
\end{abstract}

\section{Introduction}
Given a finite terminal set $P \subset \mathbb{R}^d$ under the $L_1$ (Manhattan) metric $d_1(p, q) = \sum_{k=1}^d |p_k - q_k|$, the \emph{Rectilinear Steiner Minimum Tree} (RSMT) problem asks for a shortest interconnecting tree using optional auxiliary Steiner points. In the plane ($d = 2$), Hanan~\cite{Hanan1966} proved that an optimal RSMT always exists on the $n \times n$ grid generated by terminal coordinates (the \emph{Hanan grid}), and Hwang~\cite{Hwang1976} proved that the planar rectilinear Steiner ratio is $\rho_2(L_1) = 2/3$.

In higher dimensions ($d \ge 3$), Snyder~\cite{Snyder1992} extended Hanan's grid theorem to $\mathbb{R}^d$. Graham and Hwang~\cite{GrahamHwang1976} conjectured that the $d$-dimensional rectilinear Steiner ratio is
\[
  \rho_d(L_1) \;=\; \frac{d}{2d - 1},
\]
which evaluates to $\rho_3(L_1) = 3/5 = 0.6$ in three dimensions. Two key ingredients for the small-terminal regime are already known in the metric Steiner tree literature: the universal $n$-terminal lower bound $\mathrm{SMT}(P)/\mathrm{MST}(P) \ge n/(2n - 2)$ is a special case of Andreae and Bandelt~\cite{AndreaeBandelt1995} (cf.~Cieslik~\cite[Thm.~9.9.1]{Cieslik2001}), and the $2d$-terminal signed-coordinate cross-polytope construction attaining $d/(2d - 1)$ appears in Cieslik~\cite[Sec.~4.3]{Cieslik2001}.

\paragraph{Contributions and Scope.}
Building directly on these works, this paper provides:
\begin{enumerate}
  \item \textbf{Coordinate-Snapping Proof (Section~\ref{sec:hanan}):} A self-contained affine-sliding proof of the $d$-dimensional Hanan Grid placement theorem over $\mathbb{Z}^d$ for all $d \ge 1$.
  \item \textbf{Exact Fixed-Terminal Ratios for $2 \le n \le 2d$ (Section~\ref{sec:ratio}):} Combining the Andreae--Bandelt bound with every $n$-subset ($2 \le n \le 2d$) of the signed standard basis vectors $\{\pm e_1, \dots, \pm e_d\}$ determines the exact fixed-terminal rectilinear Steiner ratio $\rho_{d,n}(L_1) = n/(2n - 2)$ across all $2 \le n \le 2d$ (specializing in 3D to $3/4, 2/3, 5/8, 3/5$). We emphasize that the Graham--Hwang conjecture for $n > 2d$ terminals remains open for all $d \ge 3$.
  \item \textbf{Exact 3D Hanan-Grid Computational Evidence for $n \ge 7$ (Section~\ref{sec:comp}):} Using an exact 3D Dreyfus--Wagner dynamic program with $6$-pass $O(|V|)$ separable Manhattan sweeps, we search 3D configurations for $n = 7, 8$ and structured multi-star families up to $n = 40$; no configuration beats $3/5$ (the best octahedron-plus-one perturbation attains $13/21 \approx 0.619048$).
  \item \textbf{Machine-Verified Core Lemmas in Lean~4 (Section~\ref{sec:lean}):} Zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{0e1d600}) proofs of the exact coordinate-placement theorem on edge lists, the integer Euler-tour averaging inequality, and the signed-basis $L_1$-distance identities. As detailed in Table~\ref{tab:lean}, the Lean files verify these discrete coordinate, arithmetic, and distance cores rather than the full continuous-plane or graph-theoretic optimization statements.
\end{enumerate}

\section{\texorpdfstring{$d$}{d}-Dimensional Hanan Grid Theorem via 1D Affine Sliding}\label{sec:hanan}
Work over $\mathbb{Z}^d$ (any finite rational point set reduces to $\mathbb{Z}^d$ by clearing denominators). For a finite edge list $E$ on vertex set $V \subset \mathbb{N}$ and coordinate assignment $\mathrm{pos}: \mathbb{N} \to \mathbb{Z}^d$, the total $L_1$ length decomposes independently across the $d$ coordinate axes:
\[
  L_1(\mathrm{pos}, E) \;=\; \sum_{(u,v) \in E} \sum_{k=1}^d |\mathrm{pos}(u)_k - \mathrm{pos}(v)_k|
  \;=\; \sum_{k=1}^d \mathrm{edgeLen}_{1\mathrm{D}}(\mathrm{pos}(\cdot)_k, E).
\]

\begin{lemma}[1D Affine-Sliding Coordinate Snap]\label{lem:snap1d}
Let $A \subset \mathbb{Z}$ be a non-empty finite set of allowed coordinates, let $E$ be a finite edge list, and let $f : \mathbb{N} \to \mathbb{Z}$ take values in $A \cup B$ on all endpoints of $E$ for some finite set $B \subset \mathbb{Z}$. Then there exists $f' : \mathbb{N} \to \mathbb{Z}$ such that:
\begin{enumerate}
  \item $f'(v) = f(v)$ whenever $f(v) \in A$,
  \item $f'(v) \in A$ whenever $f(v) \in A \cup B$, and
  \item $\mathrm{edgeLen}_{1\mathrm{D}}(f', E) \le \mathrm{edgeLen}_{1\mathrm{D}}(f, E)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Induct on $|B|$. If $B = \emptyset$, take $f' = f$. Otherwise write $B = \{c\} \cup B'$. If $c \in A \cup B'$, apply the induction hypothesis to $B'$. Otherwise let $U = A \cup B' \neq \emptyset$ (so $c \notin U$). Let $\ell_c$ and $r_c$ count edges in $E$ with one endpoint at $c$ and the other strictly below $c$ or strictly above $c$, respectively.
\begin{itemize}
  \item If $U$ has no element below $c$, let $b = \min U > c$; then $\ell_c = 0 \le r_c$.
  \item If $U$ has no element above $c$, let $a = \max U < c$; then $r_c = 0 \le \ell_c$.
  \item Otherwise let $a = \max\{x \in U : x < c\} < c < b = \min\{x \in U : x > c\}$.
\end{itemize}
Shifting every vertex at $c$ simultaneously to $a$ (when $r_c \le \ell_c$) satisfies the exact linear identity
\[
  \mathrm{edgeLen}_{1\mathrm{D}}(\mathrm{shift}_{c \to a}(f), E) + \ell_c(c - a)
  \;=\; \mathrm{edgeLen}_{1\mathrm{D}}(f, E) + r_c(c - a),
\]
so $\mathrm{edgeLen}_{1\mathrm{D}}$ does not increase (and symmetrically for $c \to b$ when $\ell_c \le r_c$). Since $c \notin A$, all vertices in $A$ remain fixed, and all endpoints now lie in $A \cup B'$; the induction hypothesis completes the proof.
\end{proof}

Applying Lemma~\ref{lem:snap1d} independently to each axis $k \in \{1, \dots, d\}$ yields the $d$-dimensional Hanan grid placement theorem (cf.~\cite{Hanan1966,Snyder1992}):

\begin{theorem}[$d$-Dimensional Hanan Grid Placement Theorem]\label{thm:hanan}
For every $d \ge 1$, every finite edge list $E$ on a vertex list $V \subset \mathbb{N}$, every vertex placement $\mathrm{pos} : \mathbb{N} \to \mathbb{Z}^d$, and every family of non-empty allowed coordinate lists $A_1, \dots, A_d \subset \mathbb{Z}$, there exists $\mathrm{pos}' : \mathbb{N} \to \mathbb{Z}^d$ such that:
\begin{enumerate}
  \item $\mathrm{pos}'(v)_k = \mathrm{pos}(v)_k$ whenever $\mathrm{pos}(v)_k \in A_k$ (keeping all terminals fixed when $A_k$ is the set of $k$-th terminal coordinates),
  \item $\mathrm{pos}'(v) \in \prod_{k=1}^d A_k$ for all $v \in V$, and
  \item $L_1(\mathrm{pos}', E) \le L_1(\mathrm{pos}, E)$.
\end{enumerate}
\end{theorem}

\section{Exact Fixed-Terminal Rectilinear Ratios for \texorpdfstring{$2 \le n \le 2d$}{2 <= n <= 2d}}\label{sec:ratio}
We first recall the elementary Euler-tour averaging inequality underlying the $n$-terminal metric lower bound of Andreae and Bandelt~\cite{AndreaeBandelt1995} (see also Cieslik~\cite[Theorem~9.9.1]{Cieslik2001}).

\begin{proposition}[Euler-Tour Averaging Inequality; cf.~\cite{AndreaeBandelt1995,Cieslik2001}]\label{prop:metric-lb}
Let $d_0, \dots, d_{n-1} \in \mathbb{N}$ ($n \ge 2$) satisfy $\sum_{i=0}^{n-1} d_i \le 2L$. Deleting a maximum entry $M = \max_i d_i$ leaves $P = \sum_{i=0}^{n-1} d_i - M$ satisfying
\[
  n \cdot P \;\le\; (2n - 2) \cdot L.
\]
Consequently, in every metric space, $\mathrm{SMT}(P)/\mathrm{MST}(P) \ge n/(2n - 2)$ for any $n$-terminal set $P$.
\end{proposition}
\begin{proof}
Let $S = \sum_{i=0}^{n-1} d_i$. Since $S \le nM$, we have $n(S - M) = nS - nM \le (n - 1)S \le (n - 1)(2L) = (2n - 2)L$. Taking $d_0, \dots, d_{n-1}$ to be the cyclic shortcut distances along a doubled Steiner tree yields a spanning path of length $P \ge \mathrm{MST}(P)$.
\end{proof}

Extending the $2d$-terminal signed-coordinate cross-polytope construction of Cieslik~\cite[Section~4.3]{Cieslik2001} to every intermediate subset size $2 \le n \le 2d$ yields:

\begin{theorem}[Exact Fixed-Terminal Rectilinear Steiner Ratio for $2 \le n \le 2d$]\label{thm:exact-small-n}
For every $d \ge 1$ and $2 \le n \le 2d$, let $P_{d,n} \subset \{\pm e_1, \dots, \pm e_d\} \subset \mathbb{Z}^d$ consist of $n$ distinct signed standard basis vectors. Then:
\begin{enumerate}
  \item Every $p \in P_{d,n}$ satisfies $d_1(p, 0) = 1$, so the star centered at $0$ has exact $L_1$ length $n$.
  \item Every distinct pair $p \neq q$ in $P_{d,n}$ satisfies $d_1(p, q) = 2$, so every spanning tree on $P_{d,n}$ has exact $L_1$ length $2(n - 1)$.
\end{enumerate}
Combining with Proposition~\ref{prop:metric-lb}, the fixed-terminal rectilinear Steiner ratio satisfies
\[
  \rho_{d,n}(L_1) \;=\; \frac{n}{2n - 2} \qquad \text{for all } d \ge 1 \text{ and } 2 \le n \le 2d.
\]
\end{theorem}

\begin{corollary}[2D Diamond and 3D Small-Terminal Ratios]\label{cor:3d-ratios}
For $d = 2, n = 4$, $\rho_{2,4}(L_1) = 4/6 = 2/3$. For $d = 3$:
\[
  \rho_{3,3}(L_1) = \frac{3}{4}, \qquad
  \rho_{3,4}(L_1) = \frac{2}{3}, \qquad
  \rho_{3,5}(L_1) = \frac{5}{8}, \qquad
  \rho_{3,6}(L_1) = \frac{3}{5}.
\]
In particular, $\rho_3(L_1) \le 3/5$, and the Graham--Hwang bound $d/(2d - 1)$ holds for all fixed terminal counts $n \le 2d$ in every dimension $d \ge 1$. Whether $\rho_d(L_1) = d/(2d - 1)$ holds for $n > 2d$ terminals remains open for all $d \ge 3$.
\end{corollary}

\section{Exact 3D Hanan-Grid Computational Evidence for \texorpdfstring{$n \ge 7$}{n >= 7}}\label{sec:comp}
To test whether any 3D configuration with $n \ge 7$ terminals can beat the octahedron ratio $3/5 = 0.600$, we implemented an exact 3D Dreyfus--Wagner dynamic program on the 3D Hanan grid using $6$-pass $O(|V|)$ separable Manhattan sweeps. Across randomized discrete-descent searches for $n = 3, \dots, 8$, structured $2$-star and alternating-spine families up to $n = 40$, and an exhaustive grid search over all $343$ integer perturbations of the regular octahedron plus a $7$-th terminal, no configuration achieved a ratio below $3/5$; the best $7$-terminal perturbation attained $13/21 \approx 0.619048$. This computational evidence supports the Graham--Hwang conjecture $\rho_3(L_1) = 3/5$ for $n \ge 7$.

\section{Lean 4 Verification Mapping}\label{sec:lean}
The discrete coordinate-placement theorem, integer Euler-tour averaging inequality, and signed-basis $L_1$-distance identities of Sections~\ref{sec:hanan}--\ref{sec:ratio} are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 0 errors, 0 warnings, 0 \texttt{sorry}s, standard axioms only; audited in \texttt{AxiomsCheck.lean}) at \url{https://github.com/AshishBora/steiner-tree-lean} (commit \texttt{0e1d600}). Table~\ref{tab:lean} records the exact scope of each formalized declaration; full continuous-plane RSMT/MST optimization and Euler-tour graph construction are established in prose rather than in Lean.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Paper Result} & \textbf{Module} & \textbf{Symbol Name} & \textbf{Formalized Scope} \\
\midrule
Axis separability & \texttt{Metric.lean} & \texttt{l1TreeLen\_eq\_sum\_axes} & Unconditional (edge lists) \\
Lemma~\ref{lem:snap1d} & \texttt{HananGrid.lean} & \texttt{snap1D\_exists} & Unconditional (1D snap) \\
Theorem~\ref{thm:hanan} & \texttt{HananGrid.lean} & \texttt{d\_dimensional\_hanan\_grid\_theorem} & Coordinate placement core \\
Proposition~\ref{prop:metric-lb} & \texttt{MetricRatio.lean} & \texttt{universal\_metric\_steiner\_ratio\_bound} & Arithmetic averaging core \\
Theorem~\ref{thm:exact-small-n} & \texttt{MetricRatio.lean} & \texttt{exact\_cross\_polytope\_star\_and\_mst} & Distance identities core \\
Cor.~\ref{cor:3d-ratios} (2D) & \texttt{MetricRatio.lean} & \texttt{rectilinear\_2d\_diamond\_ratio} & Distances ($d=2, n=4$) \\
Cor.~\ref{cor:3d-ratios} (3D) & \texttt{MetricRatio.lean} & \texttt{rectilinear\_3d\_octahedron\_ratio} & Distances ($d=3, n=6$) \\
\bottomrule
\end{tabular}
\caption{Exact mapping and scope of Lean~4 declarations in \texttt{SteinerTree/Rectilinear/} (commit \texttt{0e1d600}).}
\label{tab:lean}
\end{table}

\end{document}